\documentclass[10pt]{article}
\usepackage[a4paper,margin=.94in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{19,57,85}
\definecolor{sea}{RGB}{0,100,101}
\usepackage[colorlinks=true,allcolors=sea,pdfauthor={Jiahe Ying},
 pdftitle={Minimal free resolutions of apolar algebras of binomials}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\m}{\mathfrak m}
\newcommand{\one}{\mathbf 1}
\newcommand{\B}{\mathcal B}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Minimal free resolutions of apolar algebras\\[3pt] of binomials\par}
\medskip
{\large Jiahe Ying\par}
\vspace{2pt}
{\small School of Physics, Peking University\par}
\smallskip
{\small 29 December 2026}
\end{center}
\begin{abstract}
We determine the minimal graded free resolution of the apolar algebra of any homogeneous binomial, answering a question of Altafi and collaborators. A filtration by lengths of paired multiplication chains gives a three-column complex of products of pure power ideals. Its Koszul lifts commute strictly. We identify all scalar cancellations, obtaining a formula for every graded Betti number over any field in the divided-power convention. For fixed degree, ambient dimension and number of differing coordinates, one binomial maximizes all total Betti numbers simultaneously. For $n\ge8$ variables the largest sum of Betti numbers requires exactly eight differing coordinates, four on each side, from degree $220$ onwards. If the embedding dimension must be $n$, the sharp starting degree is $n+124$.
\end{abstract}

\section{A question about equations and their relations}
Let $K$ be a field, $P=K[x_1,\ldots,x_n]$ with the standard grading, and
\[
 \Phi=X^{[\alpha]}-cX^{[\gamma]},\qquad
 \alpha\ne\gamma,\quad |\alpha|=|\gamma|=d,\quad c\in K^\times .
\]
The contraction $x^v\circ X^{[u]}$ is $X^{[u-v]}$ for $v\le u$ coordinatewise and zero otherwise. Put
$A_\Phi=P/\Ann_P(\Phi)$. In characteristic zero this includes ordinary differentiation. For the ordinary binomial $X^\alpha-\lambda X^\gamma$ use $c=\lambda\gamma!/\alpha!$, with multi-index factorials. The algebra is Artinian Gorenstein, since any nonzero contraction can be contracted further to a nonzero scalar.

Altafi, Dinu, Masuti, Mir\'o-Roig, Seceleanu and Villamizar~\cite[Section 4, (6)]{Open} ask for a minimal free resolution of $A_\Phi$. The three-variable case is treated in~\cite[Theorem 4.1]{ADF}. The complete intersections, characterized in~\cite{DG,Sh}, have Koszul resolutions. For disjoint supports in degree at least three see also the Betti formulas for connected sums over the field~\cite[Theorem 3.7 and Corollary 3.8]{Sum}. More general connected sums occur in~\cite[Proposition 3.3]{ADF} and~\cite[Proposition 4.19]{IMS}. We allow arbitrary overlap and any two nonzero coefficients.

Write $\beta_{i,j}=\dim_K\Tor_i^P(A_\Phi,K)_j$, $\beta_i=\sum_j\beta_{i,j}$ and
$\B_\Phi(t,z)=\sum_{i,j}\beta_{i,j}t^iz^j$. Call a coordinate \emph{active} if $\alpha_i\ne\gamma_i$ and \emph{passive} otherwise. Of the active coordinates, let $r$ have $\alpha_i<\gamma_i$ and $s$ have $\alpha_i>\gamma_i$.

\begin{theorem}\label{main}
The construction in Sections~\ref{layers}--\ref{minimal} gives the matrices of a minimal graded free resolution of $A_\Phi$. Formula~\eqref{graded} gives $\B_\Phi$ from subset sums of the exponents, independently of $K$ and $c$. In particular, if $n,r,s$ and the four flags $\tau_x,\tau_y,\epsilon_x,\epsilon_y$ of Section~\ref{minimal} are fixed, the total Betti polynomial is affine in the shorter maximum chain length $q$. Its increment per layer is
\[
 (1+t)^{n-r-s}\frac{(1+t)^2}{t}
 \big((1+t)^r-1-t^r\big)\big((1+t)^s-1-t^s\big).
\]
\end{theorem}

The generator count can obscure the behaviour of higher syzygies. In ten variables with embedding dimension ten and socle degree eighteen, the largest $\beta_1$ is $61$, but any binomial with this many generators has smaller total resolution size than an example with just $46$ generators. Sections~\ref{extreme} and~\ref{eight} give sharp bounds and explain this discrepancy.

\paragraph{Relation to earlier work.}
A companion manuscript~\cite{Ying} counts the generators by pairing monomial chains. We recall this argument in the stronger form of a filtration with explicit module quotients. All proofs here are self-contained apart from standard facts on free resolutions.

\newpage
\section{The filtration by diagonal length}\label{layers}
A coordinate with $\alpha_i=\gamma_i=m$ contributes the factor $K[x_i]/(x_i^{m+1})$. Indeed the distinct surviving contractions in this variable are linearly independent, so the apolar ideal is the sum of the ideal on the other variables and $(x_i^{m+1})$. Tensor the resolution on the other variables with the two-term resolution of this factor over $K$. This multiplies $\B_\Phi$ by $1+tz^{m+1}$, even if $m=0$.

Henceforth work in the active ring $R=K[\mathbf x,\mathbf y]$, renumbered according to the two inequalities above. Let $\Omega$ have the coordinatewise maximum exponents $a_i-1,b_j-1$. Set
\[
 e=\prod_{i=1}^r x_i^{E_i},\qquad f=c\prod_{j=1}^s y_j^{F_j},\qquad
 D=\sum_i E_i=\sum_j F_j ,
\]
where $E_i,F_j$ are the positive absolute differences. Thus $a_i>E_i$ and $b_j>F_j$. The active form is $(e-f)\circ\Omega$, so its ideal is
\[
 I=J:(e-f),\qquad J=(x_i^{a_i},y_j^{b_j}).
\]
For $k\ge0$ put
\[
 U_k=(x_i^{(a_i-kE_i)_+}:1\le i\le r),\qquad
 V_k=(y_j^{(b_j-kF_j)_+}:1\le j\le s),\qquad u_+=\max(u,0).
\]
Each ideal lives on its own side and is extended to $R$ when necessary. The products $U_i V_j$ are tensor products over $K$. Set
\[
 q_x=\min_i\lceil a_i/E_i\rceil,\qquad q_y=\min_j\lceil b_j/F_j\rceil,\qquad
 q=\min(q_x,q_y)\ge2.
\]
These are the two nilpotency indices in $R/J$ and their minimum. In particular $U_{q_x}$ is the unit ideal. For $1\le k\le q$, put
\[
 G_k=\sum_{i=0}^{k-1}e^i f^{k-1-i},\qquad
 I_0=J,\qquad I_k=I_{k-1}+G_k U_k V_k.
\]

\begin{lemma}\label{filter}
We have $I_q=I$. Multiplication by $G_k$ induces an isomorphism
\[
 \big((U_k/U_{k-1})\otimes_K(V_k/V_{k-1})\big)(-(k-1)D)
 \ \xrightarrow{\ \sim\ }\ I_k/I_{k-1}.
\]
\end{lemma}
\begin{proof}
Since $(e-f)G_k=e^k-f^k$, the proposed layers are in $I$. In each pure power quotient, multiplication by the corresponding monomial partitions the standard monomials into chains. On the $y$ side take actual iterates of $f$, including the scalar. A pair of lengths $h,l$ gives a rectangle with basis $Me^if^j$, $0\le i<h$, $0\le j<l$, where $M$ is the product of the two bottom monomials.

On this rectangle multiplication by $e-f$ has kernel dimension $\min(h,l)$. Its cokernel identifies the variables of $K[u,v]/(u^h,v^l)$, and the endomorphism has equal kernel and cokernel dimensions. For $1\le k\le\min(h,l)$ the vector
\[
 M e^{h-k} f^{l-k} G_k
\]
is nonzero and lies on the diagonal $i+j=h+l-k-1$. The distinct diagonals give a kernel basis. The image of $U_k$ on the first chain consists of the last $\min(k,h)$ positions, since these are exactly the monomials killed by $e^k$. The same holds on the second chain. Thus the tensor quotient has just one basis element on this rectangle when $k\le\min(h,l)$, represented by the indicated corner, and none otherwise. Other points of the last $k$ positions on each side map to higher diagonals or zero. If $k>\min(h,l)$ the earlier diagonals already span the kernel. These statements prove well-definedness and bijectivity on bases. The map is $R$-linear by construction.
\end{proof}

\section{Three columns and their Koszul lifts}\label{three}
We first resolve $I$ by modules which are products of pure power ideals. Then we replace each module by a free complex. In the following table the letters are labels for distinct summands. Each entry in row $k\ge1$ has internal shift $-(k-1)D$.
\[
\begin{array}{c|c|c|c}
 &\text{column }2&\text{column }1&\text{column }0\\ \hline
 0 & & Z=U_0V_0 & X=U_0,\quad Y=V_0\\
 1\le k\le q & C_k=U_{k-1}V_{k-1}
 & L_k=U_{k-1}V_k,\quad R_k=U_kV_{k-1}& A_k=U_kV_k
\end{array}
\]
For example $X(w)$ denotes $w$ in the summand $X$. An arrow with the same argument in its source and target uses the natural inclusion. Augment column zero to $I$ by sending $X(w),Y(w)$ to $w$ and $A_k(w)$ to $G_k w$. With $A_0=0$, the horizontal differential $\partial$ is
\begin{align}
 Z(w)&\longmapsto X(w)-Y(w),\notag\\
 L_k(w)&\longmapsto A_k(w)-A_{k-1}(fw)-X(e^{k-1}w),\notag\\
 R_k(w)&\longmapsto A_k(w)-A_{k-1}(ew)-Y(f^{k-1}w),\label{maps}\\
 C_1(w)&\longmapsto L_1(w)-R_1(w)+Z(w),\notag\\
 C_k(w)&\longmapsto L_k(w)-R_k(w)-L_{k-1}(ew)+R_{k-1}(fw)
 \qquad(k\ge2).\notag
\end{align}
The signs use $G_k=fG_{k-1}+e^{k-1}=eG_{k-1}+f^{k-1}$ for $k\ge2$. In particular, $f$ in every arrow includes $c$.

\begin{proposition}\label{threeprop}
The augmented three-column complex is exact.
\end{proposition}
\begin{proof}
The maps exist since $eU_k\subseteq U_{k-1}$ and $fV_k\subseteq V_{k-1}$. The identities for $G_k$ show that the augmentation kills the image. For $k\ge2$, the two-step map from $C_k$ has coefficients $-f+e-e+f$ in $A_{k-1}$ and $ef-fe$ in $A_{k-2}$ when present. The two terms into $X$ cancel, as do the two into $Y$. The term $Z$ gives precisely the correction at $k=1$.

Filter the augmented complex by keeping rows through $k$ and using $I_k$ as the augmentation target. Row zero resolves $J$ since $U_0\cap V_0=U_0 V_0$. At each subsequent step the quotient complex is, up to shift and sign convention, the tensor over $K$ of the two inclusions $U_{k-1}\hookrightarrow U_k$ and $V_{k-1}\hookrightarrow V_k$, augmented to the tensor of their cokernels by Lemma~\ref{filter}. This complex is exact because the tensor is over a field. Induction proves the assertion.
\end{proof}

\paragraph{Vertical complexes.}
Use the Koszul resolution of an ideal, with a nonempty subset $S$ in degree $|S|-1$. For $U_k$ its weight is the monomial
\[
 w^x_k(S)=\prod_{i\in S} x_i^{(a_i-kE_i)_+}.
\]
The differential deletes one index with the usual alternating sign and corresponding pure power as coefficient. On singletons the differential is zero, and the augmentation gives that pure power. The $V_k$ convention is identical. At a unit ideal \emph{keep the entire list}, including every occurrence of $1$. The augmented Koszul complex is then exact by contraction along any unit entry. Elsewhere the powers are a regular sequence. For a product take the tensor complex with the usual sign $(-1)^{|S|-1}$ on the second differential. Each basis element has internal degree the degree of its weight (product of the two weights when both are present), plus the row shift $(k-1)D$ for positive rows.

\paragraph{Horizontal lifts.}
For an arrow in~\eqref{maps} with signed multiplier $m$ send a basis element to the basis element with the same subsets, multiplied by
\begin{equation}\label{lift}
 m\,\frac{w_{\rm source}}{w_{\rm target}} .
\end{equation}
When the target omits one side, first apply the augmentation on that side. Equivalently give zero unless the omitted subset is a singleton and use weight one there in the denominator. In~\eqref{lift} the shifts do not enter the weights.

\begin{proposition}\label{free}
Let $d_v$ be the tensor Koszul differential. In column $p$ set $d=\partial+(-1)^p d_v$, using the lifts~\eqref{lift}. Column $p$ in vertical degree $i$ has total degree $p+i$. This complex resolves $I$.
\end{proposition}
\begin{proof}
All ratios with their multipliers are polynomials. The inclusion from level $i-1$ to $i$ decreases each exponent in the target weight. In the reverse direction each increase is bounded by the corresponding exponent of $e$ or $f$. The same reasoning works over several steps with the indicated powers.

On a retained side deleting an index before or after a horizontal arrow gives the same coefficient up to the common Koszul sign, namely the multiplier times the original weight divided by the final weight. For a dropped side use the augmentation chain map. Horizontal composites telescope by the same ratio rule, including the composites to $X,Y$ that drop one side. Thus all cancellations in Proposition~\ref{threeprop} hold as equalities of chain maps. The sign in $d$ now gives $d^2=0$. Taking vertical homology first leaves exactly the complex of Proposition~\ref{threeprop} in vertical degree zero. The bounded double complex therefore resolves $I$.
\end{proof}

\section{All scalar cancellations}\label{minimal}
We specify both the minimal matrices and the degrees of their bases. In a graded free complex over $R$ a nonzero constant entry is a unit between equal shifts. Permute it to the top left of its matrix. Split off the corresponding pair by the rule
\begin{equation}\label{pivot}
 \begin{pmatrix}a&b\\ c'&D'\end{pmatrix}
 \ \longmapsto\ D'-c'a^{-1}b\qquad(a\in K^\times).
\end{equation}
For a pivot in $d_i$, delete the corresponding row of $d_{i+1}$ and column of $d_{i-1}$ when present. This is a homogeneous change of bases followed by deletion of a contractible summand. To obtain the quotient resolution, place $R$ in degree zero and the resolution of $I$ one step higher, using its augmentation into $R$. Apply~\eqref{pivot} until no nonzero scalar entry remains. If desired, process increasing homological degrees and break ties by the row and column order of the table and lexicographic subset order. This specifies all matrices using only the input exponents and $c$. Minimality follows since every entry then lies in $\m$. Tensor with the passive factors described in Section~\ref{layers}.

We next determine the number and degrees of the cancellations \emph{without} performing polynomial elimination. Throughout the count, homological degrees refer to $I$. We work modulo $\m$. The rank of each differential in each internal degree over $K$ counts the pairs removed there, since splitting a unit reduces that rank by one and does not change the ranks of adjacent differentials.

\paragraph{Notation for shifts.}
For $0\le k<q_x$ put
\[
 P_k=\sum_{\varnothing\ne S\subseteq[r]}t^{|S|-1}z^{\deg w^x_k(S)},
 \qquad p_k=t^{r-1}z^{\deg w^x_k([r])},\qquad \bar P_k=P_k-p_k.
\]
Write $Q_k,h_k,\bar Q_k$ for the corresponding polynomials on the $y$ side. At saturation use $P_{q_x}=Q_{q_y}=1$, the respective vertical homology polynomials. For $0\le i<q$ write
\[
 H_i=p_i\bar Q_i+\bar P_i h_i+p_i h_i .
\]
It records the pairs with at least one full subset. Set
\[
 \tau_x=\one_{\{q_x=q\}},\qquad
 \epsilon_x=\one_{\{r=1,\ a_1=qD\}},\qquad
 \eta_x=1-\tau_x+\epsilon_x
\]
and analogously $\tau_y,\epsilon_y,\eta_y$. In particular $\epsilon_x=1$ implies $\tau_x=1$.

\begin{theorem}[Graded Betti formula]\label{gradedth}
For the active quotient $R/I$ define
\begin{align*}
 W &=P_0+Q_0+tP_0Q_0+
 \sum_{k=1}^q z^{(k-1)D}(P_k+tP_{k-1})(Q_k+tQ_{k-1}),\\
 T &=\tau_y p_0+\tau_x h_0+
 z^{(q-2)D}\big(\eta_x p_{q-1}\bar Q_{q-1}
       +\eta_y\bar P_{q-1} h_{q-1}
       +(1-\tau_x\tau_y)p_{q-1}h_{q-1}\big),\\
 B &=tP_0Q_0+\sum_{i=1}^{q-1}t z^{iD}H_i
       +\sum_{i=1}^{q-2} z^{(i-1)D}H_i+T.
\end{align*}
Then
\begin{equation}\label{graded}
 \boxed{\displaystyle \B_{R/I}(t,z)=1+t\big(W-(1+t)B\big).}
\end{equation}
An empty sum is zero. The factor for the removed coordinates is $\prod_{\alpha_i=\gamma_i}(1+tz^{\alpha_i+1})$.
\end{theorem}

\begin{proof}
We first obtain $W$ by cancelling vertical pairs modulo $\m$ in the table of Section~\ref{three}.

Every horizontal inclusion raising a side from $k-1$ to $k$ vanishes modulo $\m$ since each exponent on that side drops strictly. The same holds for $Z\to X,Y$ because the dropped side has positive weight. Vertical differentials vanish except possibly in $A_q,L_q,R_q$. No scalar horizontal map enters these summands. Their outgoing arrows land in complexes with zero vertical differential, so only the induced maps on vertical homology are needed. Indeed, split the vertical vector spaces into homology representatives, boundaries and complements mapping isomorphically to the boundaries. The outgoing horizontal maps kill the boundaries by commutativity. A vertical pair can be removed even if the complement has an outgoing component, since no other source maps to its boundary. On a saturated side use a singleton of weight $1$ as homology representative, since its augmentation is $1$.

We count horizontal ranks by the bidegrees of their \emph{targets}. For a nonsaturated step the lift of $e:U_k\to U_{k-1}$ has coefficient $\prod_{i\notin S}x_i^{E_i}$, a unit exactly for $S=[r]$. The $f$ map has the analogous coefficient times $c$. Different subsets with the same degree remain distinct basis labels.

\smallskip
\noindent\emph{From column two.}
The map $C_1\to Z$ is an isomorphism modulo $\m$, giving $tP_0Q_0$. For $k\ge2$ the surviving outputs of $C_k(S,T')$ are in $L_{k-1}$ when $S$ is full and in $R_{k-1}$ when $T'$ is full. A column with either property has rank one, even if both hold. Different columns have disjoint output coordinates. Thus these arrows give $t z^{(k-1)D}H_{k-1}$.

\smallskip
\noindent\emph{From column one before the last row.}
For $k=1$ there is no scalar output. For $2\le k<q$, $L_k,R_k$ together hit $A_{k-1}(S,T')$ exactly when one or both subsets are full. Two arrows to the same coordinate contribute rank one. Neither map to $X,Y$ can be a unit, by positivity on the dropped side. This gives $z^{(k-2)D}H_{k-1}$.

\smallskip
\noindent\emph{The last row.}
Consider $L_q$. If $q<q_y$, it hits the coordinates of $A_{q-1}$ with full second subset as before. If $q=q_y$, use a singleton $\{j\}$ with $b_j\le qF_j$. The coefficient for the second side of the arrow to $A_{q-1}$ is
\[
 f/y_j^{\,b_j-(q-1)F_j}.
\]
It is a scalar exactly when $s=1$ and $b_1=qD$. Thus the two alternatives giving a scalar towards $A_{q-1}$ are encoded by $\eta_y$. In the saturated case there is also an arrow to $X$, with coefficient up to sign $\prod_{i\notin S}x_i^{(q-1)E_i}$, a unit just when $S$ is full. The same reasoning applies to $R_q$ with sides exchanged.

Pivot first on the full coordinates in $X,Y$ whenever available. Each has a unique scalar source after vertical reduction, so we can omit that source in counting the remaining rank. These pivots contribute $\tau_y p_0+\tau_x h_0$. With just one of the two target subsets full in $A_{q-1}$, the other subset is proper and the source was not used by those pivots. This gives the two terms with $\eta_x,\eta_y$. With both subsets full, there is one remaining hit precisely if the two sides do not saturate together. Indeed a nonsaturated side supplies that hit, while either saturated side has already used its full source. This proves the expression for $T$, including the singleton cases.

Summing target ranks gives $B$. Each pair removes its target and one source a homological degree higher with the same internal shift, giving $(1+t)B$. Passing from $I$ to its quotient proves~\eqref{graded}.
\end{proof}

\section{The size of the minimal resolution}\label{size}
Define polynomials for $j\ge1$ by
\[
 P(j)=(1+t)^j-1-t^j,\qquad M_j=P(j)/t,\qquad
 K_{r,s}=t(1+t)^2 M_rM_s .
\]
In particular $M_1=0$. In the next theorem all ranks are for the active ring. Each passive coordinate multiplies the total Betti polynomial by $1+t$.

\begin{theorem}[Total Betti numbers]\label{total}
Put $\rho=t^{r-1}$ and $\sigma=t^{s-1}$. When $q_x<q_y$ we have
\begin{equation}\label{strict}
 \B_{R/I}(t,1)=(q-1)K_{r,s}+(1+t)^{r+s}
      +t(1+t)(1+\rho-\epsilon_x)M_s .
\end{equation}
Interchange sides if $q_y<q_x$. When $q_x=q_y$ the answer is
\begin{equation}\label{tie}
 (q-1)K_{r,s}+(1+t)
 \big[1+t\big((1+\sigma-\epsilon_y)M_r+
              (1+\rho-\epsilon_x)M_s+\rho\sigma\big)\big].
\end{equation}
\end{theorem}
\begin{proof}
At $z=1$ write $u=M_r+\rho$, $v=M_s+\sigma$, $H=uv-M_rM_s$. These are the common values of $P_i,Q_i,H_i$ for $i<q$. Write $u_*,v_*$ for the terminal values of $P_q,Q_q$. Collecting the two sums of $H$ in Theorem~\ref{gradedth} gives
\[
 W-(1+t)B=u+v-t^2uv+(q-1)(1+t)^2M_rM_s+(1+t)H
 +(u_*+tu)(v_*+tv)-(1+t)T .
\]
In the strict case $q_x<q_y$ we have $(u_*,v_*)=(1,v)$ and
$T=\sigma(1+u)+\epsilon_x M_s$. In the equal case $(u_*,v_*)=(1,1)$ and
$T=\rho+\sigma+\epsilon_x M_s+\epsilon_y M_r$. The shift from $I$ to $R/I$ multiplies the repeated term by $t$, giving $(q-1)K_{r,s}$. Substitute the remaining values and use
$1+t(u+v+tuv)=(1+t)^{r+s}$.
\end{proof}

This proves Theorem~\ref{main}. In particular, taking the coefficient of $t$ recovers the generator counts of~\cite{Ying}. The new layers affect every intermediate homological degree when $r,s\ge2$, since $K_{r,s}$ has positive coefficients in degrees $1,\ldots,r+s-1$. With a singleton side, the total ranks are bounded in terms of the support sizes alone. The individual graded shifts still depend on the exponents.

\paragraph{A worked example.}
For exponent vectors $(2,2,1,1)$ and $(1,1,2,2)$, all four power exponents are $3$, both steps have degree $2$, and $q_x=q_y=3$. The graded formula gives the following minimal resolution, with $R(-j)^b$ denoting $b$ summands.
\[
\begin{split}
0\longrightarrow R(-10)&\longrightarrow R(-7)^4\oplus R(-6)^9
 \longrightarrow R(-5)^{24}\\
 &\longrightarrow R(-4)^9\oplus R(-3)^4
 \longrightarrow R\longrightarrow A_\Phi\longrightarrow0.
\end{split}
\]
For $(m,m,m-1,m-1)$ and $(m-1,m-1,m,m)$ with $m\ge1$, increasing $m$ by one increases the vector of ranks by $(0,4,8,4,0)$. The constant increment comes from pairs of nonempty proper subsets of the two sides.

\section{Sharp bounds for the total Betti numbers}\label{extreme}
Write $F\preceq G$ if $G-F$ has nonnegative coefficients. This order compares the numbers of summands in each homological degree, without requiring their internal shifts to agree. Fix $n,d$ and the number $m=r+s$ of active coordinates. We allow either of two conventions. For $n$ ambient variables put $\delta=d$. If $A_\Phi$ is required to have embedding dimension $n$, put $\delta=d-(n-m)$, since each passive variable must occur. In either case $\delta$ bounds the degree on the active coordinates.

For $1\le r\le s$ with $s\ge2$, denote the right sides of~\eqref{strict} and~\eqref{tie}, with both $\epsilon$'s set to zero and $q=k+1$, by $S_k(r,s)$ and $E_k(r,s)$, respectively. The strict case here places the shorter chains on the side of size $r$. Define
\[
 k=\begin{cases}
 1&r=1,\\
 \lfloor(\delta+s)/(2s)\rfloor&r\ge2,
 \end{cases}
 \qquad
 F_\delta(r,s)=
 \begin{cases}
 E_k(r,s)&\delta<2ks,\\
 S_k(r,s)&\delta\ge 2ks.
 \end{cases}
\]
\begin{theorem}[Simultaneous maximum]\label{max}
Suppose $m\ge3$ and $\delta\ge\lceil m/2\rceil$. For fixed active side sizes $r\le s$ with $s\le\delta$, the coefficientwise maximum of $\B_\Phi(t,1)$ is $(1+t)^{n-m}F_\delta(r,s)$. Allowing the split to vary, the maximum is
\begin{equation}\label{balance}
 (1+t)^{n-m} F_\delta\big(\lfloor m/2\rfloor,\lceil m/2\rceil\big).
\end{equation}
In each case a single binomial attains the entire polynomial. For $m=2$ the polynomial is always $(1+t)^n$.
\end{theorem}

\begin{proof}
\emph{Degree cost.}
On the active coordinates $|\Omega|\le\delta+D$. Both $(q-1)$st powers survive, so $|\Omega|\ge2(q-1)D$. In the strict case the longer side contributes at least $qD$, raising the lower bound to $(2q-1)D$. Thus $D\ge s$ and
\[
 \delta\ge(2q-3)s,\qquad
 \delta\ge 2(q-1)s\quad\text{if }q_x\ne q_y.
\]
The possible upper bounds at a fixed $q$ are ordered. The strict polynomial with the smaller side first dominates its reversal, since
\[
 (1+t^{r-1})P(s)\succeq(1+t^{s-1})P(r).
\]
Indeed $P(s)$ dominates both $P(r)$ and $t^{s-r}P(r)$ by adjoining extra elements to a ground set, respectively excluding or including all of them. The flags $\epsilon_x,\epsilon_y$ can only lower the polynomials.

\emph{Comparison of successive lengths.}
Direct subtraction gives, independently of $k$,
\[
 D_{r,s}:=S_k(r,s)-E_k(r,s)
 =(1+t)\big((1+t)^rP(s-1)+t^r+t^{s-1}\big)\succeq0 .
\]
For $r\ge2$ we also have $D_{r,s}\preceq K_{r,s}$. To verify it put $L=(1+t)M_r$. Then
\[
 \frac{K_{r,s}-D_{r,s}}{1+t}
 =(1+t)\big(L-(1+t)^{r-1}\big)P(s-1)
 +t(L-t^{r-1})+t^{s-1}(L-1).
\]
Here $M_r\succeq(1+t)^{r-2}$ by counting subsets containing a specified element but omitting another. Thus
$E_k\preceq S_k\preceq E_{k+1}$. The degree cost gives exactly the upper bound $F_\delta$. When $r=1$ the increment vanishes. A strict inequality of cutoffs requires $\delta\ge2s$, and we use $k=1$ throughout. If both sides are singletons Theorem~\ref{total} directly gives the assertion.

\emph{Attainment.}
Use passive exponents all zero in the ambient convention and all one in the embedding-dimension convention. Take $D=s$, each $F_j=1$, and any composition of $s$ into $r$ positive entries $E_i$. Start the active exponents of $\Omega$ at
\[
 (kE,kF)\quad\text{if }\delta<2ks,\qquad
 (kE,(k+1)F)\quad\text{otherwise}.
\]
Their sum is at most $\delta+s$. Add the difference to one $y$ exponent. Another $y$ exponent stays fixed since $s\ge2$, so the cutoffs are $k+1,k+1$ or $k+1,k+2$. For $r=1$ we have $a_1=s+1<2s$ and hence $\epsilon_x=0$. Contract $\Omega$ by $e-f$ to obtain the required binomial. Every active coordinate occurs and no first contractions of distinct variables can share a dual monomial, since such a coincidence between the two terms would force $D=1$. Thus there is no active linear annihilator, as required also in the full embedding-dimension case.

\emph{Balancing.}
Suppose $s\ge r+2$. We compare $(r,s)$ with $(r+1,s-1)$ at the same $k$. The recurrence $P(j+1)=(1+t)P(j)+t+t^j$ gives
\[
 P(r+1)P(s-1)-P(r)P(s)
 =(t+t^r)P(s-1)-(t+t^{s-1})P(r)\succeq0,
\]
by the same subset argument. Hence $K$ does not decrease. For the strict case at $k=1$, the difference $S_1(r+1,s-1)-S_1(r,s)$ divided by $1+t$ is
\[
 (1+t^r)P(s-1)-(1+t)(1+t^{s-2})P(r)
 -(1+t^{r-1})(t+t^{s-1}).
\]
Its first term dominates $(1+t^{s-2})P(r+1)$, since $s-1\ge r+1$. Substitution of the recurrence gives zero as a lower bound. This proves the comparison for every $S_k$. For $E_k$ it suffices to note that
\[
 \frac{D_{r,s}-D_{r+1,s-1}}{1+t}
 =(1+t)^r(t+t^{s-2})+t^r-t^{r+1}+t^{s-1}-t^{s-2}\succeq0 .
\]
Indeed the first product supplies both subtracted monomials. Reducing $s$ by one preserves the degree inequality for the old $k$ and type. The new optimum thus dominates this comparison value, including when the old $r=1$. Iteration proves~\eqref{balance}.
\end{proof}

\section{Why eight coordinates?}\label{eight}
Let $\ell(\Phi)=\sum_i\beta_i$ denote the total number of free summands, including the initial copy of the polynomial ring. Maximizing $\ell$ allows the number of active coordinates to vary. This changes the problem even though all passive factors are complete intersections.

\begin{theorem}[Sharp stabilization]\label{eightth}
Fix $n\ge8$. Every maximizer of $\ell(\Phi)$ among degree-$d$ binomials has $r=s=4$ in the following ranges.
\[
\begin{array}{lc}
\text{ambient ring in }n\text{ variables} & d\ge220\\
\text{embedding dimension }n\text{ in that ring} & d\ge n+124
\end{array}
\]
Both starting degrees are best possible for every such $n$. In these ranges the exact maximum is $2^{n-8}F_\delta(4,4)|_{t=1}$ with $\delta=d$ or $d-(n-8)$ respectively. In particular
\[
 \max_{\deg\Phi=d}\frac{\ell(\Phi)}{2^n}=\frac{49}{128}\,d+O_n(1).
\]
\end{theorem}

\begin{proof}
Normalize by $2^n$, so that passive factors cancel. Write $u=d$ in the ambient convention and $u=d-n$ in the other. We compare the two cases simultaneously by writing $\delta=u+\nu(r+s)$ with $\nu=0,1$, respectively. Throughout the proof $u\ge123$.

\emph{Reduction to equal sides.}
Take $r\le s$. For fixed $s\ge2$ and fixed feasible $\delta$, put $x=2^r$, $y=2^s$. At $t=1$ the normalized values of $E_k$ and $S_k$ are
\begin{equation}\label{numbers}
 \frac{4k(x-2)(y-2)}{xy}
 +\begin{cases}
 4(x+y-3)/(xy)&\text{equal cutoffs},\\
 1+4(y-2)/(xy)&\text{strict cutoffs}.
 \end{cases}
\end{equation}
Each is strictly increasing in $x$ for $k\ge1$, since the coefficient of $1/x$ is negative. Any choice of $k$ and type used in $F_\delta(r,s)$ satisfies its degree cost at $(s,s)$ as well. The comparison $E_k\preceq S_k\preceq E_{k+1}$ there bounds this choice by the optimum at $(s,s)$. This applies even if the original $r$ is one. Increasing the allowed degree can only raise the optimum, by the same comparison. Thus for this $s$ we may bound the normalized total by the value for $(s,s)$ at $v=u+2\nu s$, strictly if $r<s$. We use this upper bound even if $2s>n$. The case $s=1$ gives just one after normalization.

\emph{The rounding term.}
Put $x=2^s$, $a_s=(1-2/x)^2$ and $b_s=4(2x-3)/x^2$. Write $L_s(v)=2^{-2s}F_v(s,s)|_{t=1}$ and let $j$ be the residue of $v$ in $[0,2s-1]$. The strict constant in~\eqref{numbers} exceeds the equal one by $a_s$. Substitution of $k=\lfloor(v+s)/(2s)\rfloor$ gives
\begin{equation}\label{saw}
 L_s(v)=\frac{2a_s}{s}v+b_s+a_s\omega_s(j),
 \qquad
 \omega_s(j)=\begin{cases}1-2j/s&0\le j<s,\\
 4-2j/s&s\le j<2s .
 \end{cases}
\end{equation}
In particular $-1+2/s\le\omega_s(j)\le2$ and $b_s+2a_s=2-4/x^2<2$. The slopes at $s=2,3,4,5$ are $1/4,3/8,49/128,45/128$, respectively. For $s\ge6$ the slope is at most $1/3$.

The lower bound for $s=4$ is
\[
 L_4(u+8\nu)\ge (49u+9+392\nu)/128 .
\]
For $s\ge6$ the corresponding upper bound is $u/3+2+4\nu$, since $4a_s\le4$. For $s=2,5$ use $u/4+2+\nu$ and $45(u+10\nu)/128+2$, respectively. Each is strictly smaller than the lower bound for $s=4$ when $u\ge123$.

\emph{The last competitor.}
For $s=3$ the upper bound with the actual intercept is $(48u+248+288\nu)/128$. Hence
\[
 128\big(L_4(u+8\nu)-L_3(u+6\nu)\big)\ge u-239+104\nu .
\]
By~\eqref{saw} the lower bound for $s=4$ is attained only at $u\equiv3\pmod8$, and the upper bound for $s=3$ only at $u\equiv3\pmod6$. At any other residue the respective bounds improve by at least $49/128$ or $48/128$. Thus unless $u\equiv3\pmod{24}$ the right side improves by at least $48$. This gives strict positivity for $u\ge220$ if $\nu=0$ and $u\ge124$ if $\nu=1$. Indeed the first simultaneous adverse residues in these ranges are $243$ and $147$, respectively. At the preceding adverse residues $219$ and $123$, both bounds are attained and the differences multiplied by $128$ are $-20$ and $-12$. The splits $(3,3)$ and $(4,4)$ are both feasible, proving sharpness.
\end{proof}

\paragraph{A separation already in degree eighteen.}
For $n=10$, $d=18$ and embedding dimension ten, Theorem~\ref{max} gives the following maxima at each active count $m$. They are attained simultaneously within each column.
\[
\begin{array}{c|rrrrrrrrr}
m&2&3&4&5&6&7&8&9&10\\ \hline
\beta_1&10&14&24&25&31&35&46&51&\mathbf{61}\\
\beta_5&252&532&1232&1302&1602&1574&\mathbf{1936}&1768&1820\\
\ell&1024&2048&4608&4864&6016&6048&\mathbf{7520}&7080&7444
\end{array}
\]
Consequently no binomial maximizes every total Betti number when $m$ is allowed to vary. For example, the total-size maximum uses active maxima $(2,2,2,2,3,3,3,3)$, step exponents all one, and two passive exponents equal to one. The two terms differ in eight coordinates even though all ten variables are essential.

\paragraph{Computations and AI use.}
OpenAI models developed the arguments, drafted this paper and wrote verification code under human direction. As checks, the construction was tested against direct Koszul homology of contraction spaces over the fields of orders $2,3,101$. No result depends on these computations. No formal verification or independent human peer review is claimed.

\end{document}